\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{Eth}{0110}
\AddToHook{cmd/ttfamily/after}{\pdfnoligatures\font}
\fi
\usepackage[left=24mm,right=24mm,top=25mm,bottom=25mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,graphicx,hyperref}
\definecolor{sea}{HTML}{00665E}
\definecolor{nav}{HTML}{132E44}
\definecolor{mist}{HTML}{EBF5F2}
\definecolor{slate}{HTML}{455C6B}
\hypersetup{colorlinks=true,urlcolor=sea,linkcolor=sea,citecolor=sea,
pdftitle={Two Is the Limit},pdfauthor={Noah Erlwein},
pdfsubject={Unbiased rays for a fixed quaternionic quartet in dimension six and two optimal complex codes.}}
\newcommand{\HH}{\mathbb H}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\calU}{\mathcal U}
\newcommand{\calI}{\mathcal I}
\newcommand{\calC}{\mathcal C}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\e}{\varepsilon}
\newcommand{\hdr}[1]{{\sffamily\small\color{sea}\bfseries #1}}
\newcommand{\sub}[1]{\par\vspace{3pt}{\color{nav}\sffamily\bfseries\large #1}\par\nobreak}
\newcommand{\head}[2]{\clearpage\hdr{#1}\par\nobreak\vspace{1pt}{\color{nav}\LARGE\bfseries #2}\par\nobreak\vspace{3pt}}
\newcommand{\panel}[1]{\par\begingroup\setlength{\fboxsep}{9pt}\noindent
\colorbox{mist}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{#1}}\endgroup\par}
\newcommand{\sig}[1]{\textcolor{sea}{{#1}}}
\newcommand{\cJ}{\mathcal J}
\newcommand{\diag}{\operatorname{diag}}
\definecolor{gridgray}{HTML}{D9E0E3}
\newcommand{\pcell}[1]{{\color{#1}\rule{9.4pt}{9.4pt}}\kern1pt}
\newcommand{\firstgrid}{\vbox{\offinterlineskip%
\hbox{\pcell{white}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}}\kern1pt%
\hbox{\pcell{sea}\pcell{white}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}}\kern1pt%
\hbox{\pcell{sea}\pcell{sea}\pcell{white}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}}\kern1pt%
\hbox{\pcell{sea}\pcell{sea}\pcell{sea}\pcell{white}\pcell{sea}\pcell{sea}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}}\kern1pt%
\hbox{\pcell{sea}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{white}\pcell{sea}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}}\kern1pt%
\hbox{\pcell{sea}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{white}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}}\kern1pt%
\hbox{\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{white}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{sea}}\kern1pt%
\hbox{\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{sea}\pcell{white}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{sea}}\kern1pt%
\hbox{\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{sea}\pcell{sea}\pcell{white}\pcell{sea}\pcell{sea}\pcell{sea}}\kern1pt%
\hbox{\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{white}\pcell{sea}\pcell{sea}}\kern1pt%
\hbox{\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{white}\pcell{sea}}\kern1pt%
\hbox{\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{white}}\kern1pt%
}}
\newcommand{\secondgrid}{\vbox{\offinterlineskip%
\hbox{\pcell{white}\pcell{sea}\pcell{sea}\pcell{gridgray}\pcell{sea}\pcell{sea}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{sea}\pcell{sea}\pcell{sea}}\kern1pt%
\hbox{\pcell{sea}\pcell{white}\pcell{sea}\pcell{sea}\pcell{gridgray}\pcell{sea}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{sea}\pcell{sea}\pcell{sea}}\kern1pt%
\hbox{\pcell{sea}\pcell{sea}\pcell{white}\pcell{sea}\pcell{sea}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{sea}\pcell{sea}\pcell{sea}}\kern1pt%
\hbox{\pcell{gridgray}\pcell{sea}\pcell{sea}\pcell{white}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}}\kern1pt%
\hbox{\pcell{sea}\pcell{gridgray}\pcell{sea}\pcell{sea}\pcell{white}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}}\kern1pt%
\hbox{\pcell{sea}\pcell{sea}\pcell{gridgray}\pcell{sea}\pcell{sea}\pcell{white}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}}\kern1pt%
\hbox{\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{white}\pcell{sea}\pcell{sea}\pcell{gridgray}\pcell{sea}\pcell{sea}}\kern1pt%
\hbox{\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{white}\pcell{sea}\pcell{sea}\pcell{gridgray}\pcell{sea}}\kern1pt%
\hbox{\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{sea}\pcell{white}\pcell{sea}\pcell{sea}\pcell{gridgray}}\kern1pt%
\hbox{\pcell{sea}\pcell{sea}\pcell{sea}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{sea}\pcell{sea}\pcell{white}\pcell{sea}\pcell{sea}}\kern1pt%
\hbox{\pcell{sea}\pcell{sea}\pcell{sea}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{sea}\pcell{gridgray}\pcell{sea}\pcell{sea}\pcell{white}\pcell{sea}}\kern1pt%
\hbox{\pcell{sea}\pcell{sea}\pcell{sea}\pcell{gridgray}\pcell{gridgray}\pcell{gridgray}\pcell{sea}\pcell{sea}\pcell{gridgray}\pcell{sea}\pcell{sea}\pcell{white}}\kern1pt%
}}
\makeatletter
\def\ps@atlas{\def\@oddhead{\footnotesize\sffamily\color{slate}TWO IS THE LIMIT\hfill NOAH ERLWEIN}\let\@evenhead\@oddhead
\def\@oddfoot{\vbox{\hsize=\textwidth\color{slate}\hrule height .35pt\vskip5pt\hbox to \textwidth{\sffamily\footnotesize 26 DECEMBER 2026\hfill PREPRINT\hspace{1em}\textcolor{sea}{/}\hspace{1em}\thepage}}}\let\@evenfoot\@oddfoot}
\makeatother
\begin{document}
\thispagestyle{atlas}
{\color{sea}\rule{23mm}{2.5pt}}\par
\vspace{3pt}
{\fontsize{32}{36}\selectfont\bfseries\color{nav}Two Is the Limit\par}
{\Large\color{nav}Unbiased quaternionic rays in dimension six\\[3pt]
and twelve distinguishable complex states\par}
\vspace{4pt}
{\large Noah Erlwein}\par
\vspace{3pt}
{\small\textbf{Abstract.} For four fixed mutually unbiased bases in $\HH^6$,
the pure rays giving uniform outcomes form 384 isolated points and eight
circles. A computer-assisted proof shows that every maximal orthogonal
subset has size two. Mixtures raise the message limit to four. For the
corresponding rank-two tests in $\CC^{12}$, two inequivalent codes
attain the maximum of twelve distinguishable messages. With their respective
planes fixed, one code admits two independent angles and the other just one.
Exactly one of the four measurement triples cannot be refined into mutually
unbiased bases. This is also the only reducible triple.\par}
\vspace{3pt}
\sub{1\quad How many messages can four tests hide?}
Imagine a box with four buttons. Press any one and a number from one to six
lights up. Whatever message you put in, every button behaves like a fair die.
The receiver can skip the buttons and make a different measurement on a
single copy. How many messages can the receiver tell apart with certainty?

Start in six quaternionic dimensions. A pure message always prepares the same
state. Picture six arrows. The first button reads their squared lengths.
Take a state that passes all four tests and reverse every second arrow.
\panel{\centering
$\displaystyle
 (a,b)\quad(c,d)\quad(e,f)\qquad\longmapsto\qquad
 (a,\sig{-b})\quad(c,\sig{-d})\quad(e,\sig{-f})$
\par\smallskip
{\small The overlap vanishes.\qquad
$\displaystyle \frac16-\frac16+\frac16-\frac16+\frac16-\frac16=0$}}
The first button ignores signs. The others just swap outcomes.
Both states still look fair, yet their zero overlap lets the receiver tell
them apart. Could any pair leave room for a third pure message? No.
But if the sender can flip a coin to choose between states for the same
message, four messages fit.

\begin{center}\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lcc@{}}\toprule
Maximum number of messages & Quaternionic, $\HH^6$ & Complex, $\CC^{12}$\\\midrule
Every message pure & \sig{\textbf{2}} & \sig{\textbf{12}}\\
Mixtures allowed & \sig{\textbf{4}} & \sig{\textbf{12}}\\
Every message mixed & \sig{\textbf{3}} & \sig{\textbf{6}}\\\bottomrule
\end{tabular}
\end{center}
A mixed message uses a random choice of distinct pure states. In the
four-message example two messages are pure and two are mixed.

Why twelve? In the complex model a pure quaternionic state gives a plane.
The buttons cannot see which line you choose inside it. Picture a compass in
each of twelve fixed planes. In one code six needles can turn together
while the other six stay still. In another, all twelve have to turn together.

\head{2\quad THE MEASUREMENTS}{Four bases and the precise claim}
The arrows on page 1 are quaternions, each with four real components. We use a
right quaternionic Hilbert space. Write $i^2=j^2=-1$, $ij=-ji$ and
$\CC=\RR+\RR i$, so $jz=\bar z j$ for $z\in\CC$. A pure ray $[y]$ identifies the unit
vectors $yq$ for unit quaternions $q$. With $\ip{x}{y}=\sum_h\bar x_h y_h$,
the probability of a basis outcome $x$ is $|\ip{x}{y}|^2$.

Put $\omega=\exp(2\pi i/3)$ and $(a_0,a_1,a_2)=(1,i,j)$. The rows are indexed by
$r=0,1,2$, with two coordinates $k=0,1$ per row. Alongside the coordinate basis
$B_0$ use the six columns in each $B_{d+1}$ given by
\begin{equation}
  x_{d n \e}(r,\cdot)=\frac{\omega^{dr^2+nr}}{\sqrt6}
  (1,\e a_d),\qquad d,n\in\{0,1,2\},\quad \e=\pm1 .
  \label{basis}
\end{equation}
The complex factor acts on the left. These are the bases of \cite[Prop.~8.1]{atlas}.
All entries have squared modulus $1/6$. Within a setting the three normalized
complex chirps are orthogonal and the two sign columns are orthogonal. For two
different settings the chirp overlap $z$ satisfies $|z|^2=1/3$. Indeed, expanding its
squared modulus and summing by differences of indices leaves only the zero
difference. The full overlap is $(z+\e\e'\bar a_d z a_{d'})/2$. Since at least one
axis is complex we may factor $z$ on one side, and $\re(\bar a_d a_{d'})=0$.
The squared modulus is $1/6$, proving mutual unbiasedness.

\panel{\textbf{Theorem 1 (computer-assisted).} Let $\calU$ be the rays giving probability
$1/6$ at every outcome of $B_0,\ldots,B_3$. Then
\[
 \calU=\calI\ \sqcup\!
 \bigsqcup_{\substack{m,\ell\in\{0,1\}\\s=\pm1}}\calC_{m\ell s},
 \qquad |\calI|=384 .
\]
The members of $\calI$ are isolated. Each $\calC_{m\ell s}$ is a circle.
Every inclusion-maximal pairwise orthogonal subset of $\calU$ has size two.
Consequently no fifth mutually unbiased basis extends these four.}

\sub{Where the new assertion enters}
The earlier paper gives an explicit pair \cite[Prop.~8.2]{atlas} and shows that
this pair cannot be extended \cite[Prop.~8.3]{atlas}. It also gives the catalogue
and rules out a triple \emph{inside} it \cite[Cor.~9.3]{atlas}. A triple using an unlisted ray remained possible. Sections
4--7 prove the reverse inclusion. Section 8 verifies the orthogonality argument.
In particular the answer to the question on p.~33 of \cite{atlas} is no at \emph{every}
phase. No pair $(x,ix)$ on the four specified curves admits a third orthogonal
unbiased ray. Here $i$ multiplies on the left.

\sub{The partner argument}
The sign change $D_0$ on page 1 is self-adjoint, fixes the coordinate rays and
interchanges $x_{dn+}$ and $x_{dn-}$. For $[y]\in\calU$ it gives
$\ip{y}{D_0y}=\sum_r(|y_{r0}|^2-|y_{r1}|^2)=0$.
Hence a singleton is never maximal. This argument stands independently of the
computer-assisted classification. Conversely, if a triple existed, it could use
an entirely different pair. Proving that the partner of one particular ray cannot
be joined by a third state would leave that possibility open.

\head{3\quad THE CATALOGUE}{What does an entire circle of choices look like?}
Use raw coordinates $Y=\sqrt6\,y$. Each of its six entries has norm one.
In row $r$ write the two quaternions as
\[
       (A_r+B_rj,\ C_r+D_rj),\qquad A,B,C,D\in\CC^3 .
\]
For each label $(m,\ell,s)$ in Theorem~1 set
\[
 f=i^m,\qquad
 w=\begin{cases}-\omega^2 f^2&\ell=0,\\-f^2&\ell=1,\end{cases}
 \qquad h=(f,u,w\bar u),\qquad |u|=1,\quad u\in\CC .
\]
With $\odot$ denoting componentwise multiplication define
\begin{equation}\label{circle}
\begin{aligned}
 A&=h\odot(0,si/\sqrt2,si/\sqrt2), &D&=-A,\\
 B&=i^{-\ell}h\odot(1,i/\sqrt2,-i/\sqrt2),\\
 C&=i^\ell h\odot(1,-i/\sqrt2,i/\sqrt2).
\end{aligned}
\end{equation}
As $u$ goes around the complex unit circle these rays trace $\calC_{m\ell s}$.
The amplitude in one row turns one way and the amplitude in another turns the
opposite way. All four probability tables stay fixed. Substitution in
\eqref{basis} gives squared raw overlaps six for the noncoordinate columns.
The polynomial check described in Section~5 verifies this identity for the entire circle.

For example, choose $\ell=0$, $s=1$, $u=1$. The two values of $m$ give
$h=(1,1,-\omega^2)$ and $h=(i,1,\omega^2)$. They produce an orthogonal pair
by Section 8. Thus the paper gives an explicit pair without any root files.

\sub{Why the eight circles are disjoint}
Fix the right phase by multiplying every entry of $Y$ on the right by
$\overline{Y_{00}}$. The first entry is now one. In row order the second is
$-f^2 j$, determining $m$. The third is
\[
 \frac{i u\bar f}{\sqrt2}
       -\frac{s i u f i^{-\ell}}{\sqrt2}\,j .
\]
Its two complex components give $u$ and then $s i^{-\ell}$, whose four possible
values distinguish the four labels. This is a continuous injective parametrization
of each circle with continuous inverse on its image.

\sub{The isolated part}
In the same phase convention, read the remaining five entries in the real basis
$(1,i,j,ij)$, giving 20 real coordinates. The file
\texttt{expanded-centers.json} specifies 384 points by integers divided by $10^{14}$.
For each take a closed box of component radius $10^{-9}$. The set $\calI$ consists
of the exact roots in these boxes. Section 7 proves that every box contains one
and only one root in its interior.

One can now state the risk in the earlier argument quite concretely. There could
be a ninth circle, an isolated solution outside all 384 boxes, or a second branch
very near a known circle. A finite collection of successful searches would miss
any of these. The next step turns that risk into a bounded covering problem.

\head{4\quad REDUCTION}{From six quaternions to a real frame}
We derive the parameters before imposing a grid. This is where a singular choice
of phase could otherwise discard an entire family.

\sub{The sign sums determine a Gram matrix}
Let $X=[A,B,C,D]$ and put $H_k=\sum_r\omega^{-dr^2-nr}Y_{rk}$ for each $d,n$.
The two signs in \eqref{basis} give $|H_0+\e\bar a_dH_1|^2=6$. Separating the terms even and odd in the sign gives
\begin{equation}\label{sums}
 |H_0|^2+|H_1|^2=6,\qquad \re(\bar H_0\bar a_dH_1)=0 .
\end{equation}
Every row of $X$ has squared norm two. In the first equation the coefficient for
an ordered pair of different rows $r,s$ is an off-diagonal entry of $XX^*$.
Its character on $(d,n)$ has frequency $(r^2-s^2,r-s)$ up to common sign.
These frequencies are distinct modulo three. The second entry gives $r-s$,
and division of the first by the second gives $r+s$. Fourier orthogonality
therefore yields $XX^*=2I_3$. This step uses all three values of both $d$ and $n$.

Sum the second equation over $n$ at $d=0,1$. Orthogonality of the Fourier
characters gives, respectively, the real and imaginary parts of
$A^*C+B^*D$ equal to zero.

\sub{The missing row fixes the right phase}
Complete $X$ with one orthogonal complex row of length $\sqrt2$. Write this row
as a $2\times2$ matrix $R$, in the same row order as $(A,B,C,D)$. Each completed
column has squared norm two, so each row of $R$ has squared norm $4-3=1$.
The inner product of those rows is $-(A^*C+B^*D)=0$. Thus $R$ is unitary.
Adjust the missing row's phase to give determinant one.

Matrices of the form $\left(\begin{smallmatrix}a&b\\-\bar b&\bar a\end{smallmatrix}\right)$,
$|a|^2+|b|^2=1$, act on a row $(z,w)$ by right multiplication of $z+wj$ by $a+bj$.
Apply $R^*$ to every reshaped row. It represents one common right phase and sends
the missing row to $I_2$. Orthogonality to that row gives $D=-A$. The completed
columns now show $A,B,C$ are orthogonal with squared lengths $1,2,2$.

\sub{Two real columns and a normal}
Put $P=(B+C)/2$, $Q=(B-C)/(2i)$. Then $[A,P,Q]$ is unitary.
Since $|B_r|=|C_r|$, we have $\im(P_r\bar Q_r)=0$. Remove a row phase $g_r$
to make both entries real, taking any phase if both vanish. The last complex
direction is spanned by a real unit normal to the two real columns. Choosing row
signs to put it in the closed positive octant gives
\begin{equation}\label{frame}
 A_r=g_r e^{i\chi}N_r,\qquad P_r=g_r\rho p_r,\qquad Q_r=g_r\sigma q_r ,
 \qquad \rho,\sigma=\pm1 .
\end{equation}
Here $(N,p,q)$ is a real orthonormal frame. Conversely \eqref{frame} with
$B=P+iQ$, $C=P-iQ$, $D=-A$ gives six raw entries of norm one.

\head{5\quad THE EQUATIONS}{Seven angles, with every phase restored}
Write $c_\alpha=\cos\alpha$, $s_\alpha=\sin\alpha$ and similarly for $\beta$.
Use the frame
\[
\begin{aligned}
 N&=(c_\alpha,s_\alpha c_\beta,s_\alpha s_\beta),&
 v&=(-s_\alpha,c_\alpha c_\beta,c_\alpha s_\beta),\\
 w_0&=(0,-s_\beta,c_\beta),&
 (p,q)&=(v\cos\psi+w_0\sin\psi,\ w_0\cos\psi-v\sin\psi).
\end{aligned}
\]
At $\alpha=0$ any $\beta$ works. The tangent frame stays orthonormal at every
edge, and the signs in \eqref{frame} supply both orientations. Write
\[
 T=e^{it}=g_1g_2/g_0^2,\quad L=e^{ib}=g_0g_2/g_1^2,\quad E=e^{ic}=g_0^2.
\]
Use the closed ranges, in order,
\begin{equation}\label{domain}
 (\alpha,\beta,\psi,\chi,t,b,c)\in
 [0,\pi/2]^2\times[0,\pi]^2\times[0,2\pi]^2\times[0,\pi].
\end{equation}
Since $(g_1/g_0)^3=T/L$, the lifts are
\[
 z=e^{i(t-b+2\pi h)/3},\quad
 g_0=e^{i(c+k\pi)/2},\quad (g_1,g_2)=g_0(z,T/z),\quad
 h=0,1,2,\quad k=0,1 .
\]
Shifting $\psi$ or $\chi$ by $\pi$ is absorbed by the two signs and possibly a common
minus. A shift of $c$ by $\pi$ negates the last three scalar equations below. The
two $k$ choices restore this ambiguity. Full turns in $t,b$ permute the cube roots.
Thus the six phase lifts and four sign choices cover all rays, with possible repeats.

\sub{Residuals in the original measurements}
For $(k,j,l)$ cyclic in $(0,1,2)$, put $\delta=(L,\bar T,1)$, $\eta=(1,\omega^2,\omega^2)$,
$\lambda=(T,L,\overline{TL})$ and $\Delta=e^{2i\chi}-1$. Define
\begin{align*}
 \Gamma_k(v')&=e^{-i\chi}N_jv'_l-e^{i\chi}N_lv'_j,\qquad
 R_0=\sum_k\delta_k \Gamma_k(q),\quad R_1=\sum_k\omega^k\delta_k \Gamma_k(p),\\
 U_k&=\eta_k[1+\Delta(N_k^2+2\omega^2N_jN_l\lambda_k)],\quad
 V=\re(EU_0),\quad W=\overline{ETU_1}+ETU_2 .
\end{align*}
Using the raw sums of Section 4, substitution gives
\begin{equation}\label{res}
|H_0+\e\bar a_d H_1|^2-6=
\begin{cases}
 4\e\sigma\,\im(\omega^{-n}zR_0)& d=0,\\
 4\e\rho\,\im(\omega^{-n}zR_1)& d=1,\\
 -2\e\,[V+\re(\omega^{-n}T\bar z^2W)]& d=2 .
\end{cases}
\end{equation}
The three values of $n$ separate the constant and both first harmonics.
All phase prefactors have modulus one. No vanishing amplitude is divided out.
The real system $F=0$ thus has seven rows, the real and imaginary parts of
$R_0,R_1$, then $V$ and the two parts of $W$. To check \eqref{res},
\texttt{spectral.py} multiplies the four real components of the quaternions
and compares all 72 signed identities as Laurent polynomials in the four frame
phases and three row phases. It uses $\zeta=e^{i\pi/12}$, $\zeta^8=\zeta^4-1$.
The verifier also compares all seven compiled expressions with these polynomials.

\head{6\quad EXHAUSTION}{Where can a zero still be?}
\textbf{Lemma 2 (cover).} Every zero in \eqref{domain} lies, up to the periods in
Section 5, in one of 18 closed boxes of maximum-coordinate radius $1/20000$
about the rows of \texttt{targets.txt} divided by $2^{40}$, or in one of two tubes.
The tubes have transverse radius $1/1500$ about the following lines. In both,
$b$ is free.
\begin{center}
\begin{tabular}{ccccccc}\toprule
Line & $\alpha$ & $\beta$ & $\psi$ & $\chi$ & $t$ & $c$\\\midrule
0 & $\pi/2$ & $\pi/4$ & $0$ & $\pi/2$ & $\pi/3$ & $0$\\
1 & $\pi/2$ & $\pi/4$ & $\pi/2$ & $\pi/2$ & $\pi$ & $0$\\\bottomrule
\end{tabular}
\end{center}
\textit{Proof.} Partition the seven axes into $17,17,34,34,34,34,34$ intervals.
Starting at zero, use successive closed intervals of radius $3/32$ for $t,b$ and $3/64$
elsewhere. The three right endpoints $51/32,51/16,51/8$ exceed the required
endpoints. Overlap at the edges is harmless. The checker iterates over the first
four indices, deriving a unique group number from the indices actually used.
For each group it checks every $b,t$ pair. An exclusion from the first four rows
holds for every $c$, since $R_0$ and $R_1$ do not contain $E$. Otherwise it checks all $34$ remaining intervals.

On a cell use the same $\xi\in[-1,1]^7$ for all rows. Each row has an enclosure
$(v+d\cdot\xi+[-e,e])/2^{42}$. Appendix A derives the arithmetic bounds.
If $|v|>\sum_j|d_j|+e$, that row excludes zero. A supplied linear combination
can do the same, with every rounding error included. If the test fails, a recorded
exclusion is rejected. The only other instructions allowed are to bisect a named
axis and check \emph{both} closed halves, or to verify that the \emph{whole} cell
lies inside a destination. Only the last five axes permit period shifts. No shift
wraps the octant boundaries.

\begin{center}\small
\begin{tabular}{@{}lr@{\qquad}lr@{}}\toprule
Initial partition & Cells & Refinement & Nodes\\\midrule
All cells & 13,130,837,536 & Visited & 13,232,460\\
Excluded for all $c$ & 13,080,549,700 & Bisected & 5,999,892\\
Other direct exclusions & 49,055,160 & Single-row exclusions & 5,130,960\\
Sent to refinement & 1,232,676 & Linear combinations & 2,056,981\\
 & & Contained in destinations & 44,627\\\bottomrule
\end{tabular}
\end{center}
The checker accepts exactly one visit to each of $334,084$ groups and consumes
each instruction stream exactly. For every split a zero of the parent belongs to
at least one child. Induction from the leaves thus places every zero in a listed
destination. The replay has zero unresolved leaves. \hfill$\square$

\sub{What the accounting checks}
Totals alone can hide a repeated or omitted region. The outer check records
the actual four geometric indices. At the point of use, separate counters require
the $b$ indices in each group, the $t$ indices for each $b$, and every required
$c$ sequence to run in order from 0 through 33. Only the two $c$-independent
exclusion tests can skip a whole $c$ sequence. The proof also depends on the
index-to-interval formulas and the two-child recursion. Four controls duplicate
one index at a time. Two further controls test an invalid instruction and a
validly encoded but ineffective linear combination.

\head{7\quad LOCAL COMPLETENESS}{Inside the boxes and along the lines}
The cover tells us where a zero must be. We now prove what each region contains.
All vector norms in this section are maximum norms and matrix norms are induced
row-sum norms. The numerical bounds below are rounded outwards. The exact
rational comparisons are in \texttt{regions.py} and \texttt{physical.py}.

\sub{One inequality, two uses}
On a convex box choose a fixed rational matrix $M$ and verify, for the derivative
$J$ of the residual map $F$ with respect to the coordinates under test,
\begin{equation}\label{kappa}
 \sup_x\|I-MJ(x)\|_\infty\le\kappa<1 .
\end{equation}
For two zeros $v,w$, integrating $I-MJ$ along their segment gives
$\|v-w\|_\infty\le\kappa\|v-w\|_\infty$, proving uniqueness. At a center $x_0$
let $\eta_0\ge\|MF(x_0)\|_\infty$. Any zero is within $\eta_0/(1-\kappa)$.
In the square case, if $\eta_0+\kappa r<r$ for radius $r$, then $x-MF(x)$ maps
the box strictly inside itself and is a contraction. Its fixed point is a zero,
since \eqref{kappa} forces the square matrix $M$ to be invertible.

\sub{The 18 boxes give exactly 384 rays}
The seven-variable bound is $\kappa<0.028464$ with displacement at most
$4.437\cdot10^{-13}$ radians. Each box therefore has an interior zero.
Lift a $10^{-12}$ enclosure in all 24 ways and fix the right phase as in Section~3.
Every lifted image lies strictly in one physical box. Its largest component
deviation from that box center is at most $3.093\cdot10^{-11}$. The 432 images
reach 336 boxes once and 48 twice.

In the original 20 variables impose the five remaining unit norms and five
raw squared overlaps equal to six in each noncoordinate basis, omitting
$(n,\e)=(0,+1)$ each time. Normalization supplies the omitted probability.
The physical contraction bound is below $0.000065$ and the image radius at most
$7.65\cdot10^{-14}$. The minimum center separation exceeds $0.349$. Thus each box
contains a unique ray, including the 48 boxes reached twice.

\sub{A line needs a different test}
Fix $b$ and take only the other six derivative columns. Use all seven equations
with a $6\times7$ multiplier. Enclose each full tube over 192 closed $b$ intervals,
giving respectively $\kappa<0.178446$ and $\kappa<0.160713$. For fixed $b$ this proves \emph{at most one} transverse zero. The circle substitution
below supplies existence for every $b$.

For existence choose $g_0=f$ up to common sign. On lines $0,1$, respectively,
put $(v_1,v_2)=(\rho,\sigma),(\sigma,\rho)$. Substitution gives \eqref{circle} up to
sign, with $\ell$ the line index, $s=-v_2$, $u=v_1v_2g_1$ and $w=Tf^2$.
Indeed $g_1g_2=Tf^2$, and as $g_1$ varies
we obtain $L=g_0g_2/g_1^2=T(g_0/g_1)^3$. Every $b$ is reached.
The identity holds for free $g_1$, hence includes every lift. Each circle consists of
nonisolated points. None meets $\calI$. This proves the claimed equality of sets.

\head{8\quad ORTHOGONALITY}{Why a third state has nowhere to go}
We give the checks for the last step so that the proof does not depend on a
reader obtaining any earlier verification package. Three possible configurations
exhaust the question.

\sub{Three isolated rays}
Make a graph on the 384 physical boxes. For two rational centers, put in an edge
whenever the modulus of their \emph{raw} quaternionic overlap is at most $10^{-6}$.
Each exact raw quaternion lies within Euclidean distance $2\cdot10^{-9}$ of
its center. Expanding the difference of the two inner products bounds it by
\[
       6(4\cdot10^{-9}+4\cdot10^{-18})<3\cdot10^{-8}.
\]
Every orthogonal pair must therefore be an edge. Integer comparisons on all
$73{,}536$ pairs retain 816 candidate edges. When each edge is added the two endpoints
have no common neighbor, so the graph has no triangle. Some edges might
represent nonzero overlaps. That possibility only strengthens the exclusion.

\sub{A ray of each kind}
For every isolated ray $x$ and circle ray $y$ we obtain
\begin{equation}\label{mixed}
                 |\ip{x}{y}|>3/40 .
\end{equation}
To see how to check an entire circle, let $A_0,A_1,A_2,A_3$ be the raw overlaps
at four successive quarter turns starting at $u=i^k$. By \eqref{circle} the entries
are affine in the sine and cosine. Substituting $u=i^k(1+it)/(1-it)$ gives
\[
       \frac{A_0+(A_1-A_3)t+A_2t^2}{1+t^2},\qquad 0\le t\le1 .
\]
The squared comparison is a real quartic. Appendix B gives the exact positive
coefficient check and error margin on all $384\cdot8\cdot4=12{,}288$ arcs.

\sub{Three circle rays}
For two labels and phases let $(g,r,q)=\bar h\odot h'$, $K=i^{\ell'-\ell}$,
$x=\re(r+q)$, $y=\im(r-q)$. Expanding the normalized overlap $a+bj$ gives
\[
 6a=2K\re g+(K+ss')x,\qquad
 6b=i(s i^{-\ell'}+s'i^{-\ell})y .
\]
Here $a,b$ denote complex components. The 64 ordered label choices are checked
as identities in two independent phases. For equal $m$ but different $\ell$,
$36|a|^2=x^2+(2+x)^2\ge2$. For equal $m,\ell$ one has $q=\bar r$.
The squared norm is $1/9$ for opposite signs and $(20+16\re r)/36\ge1/9$
for equal signs. Among three rays two must repeat $m$.

Thus no triple exists. Taking different $m$ and equal $\ell$ gives zero overlap,
and every ray has a partner by Section 2. A fifth basis would require six mutually
orthogonal rays, completing the proof. \hfill$\square$

\head{9\quad WHY PURITY MATTERS}{A coin toss changes the answer}
The first button reads squared lengths. Any orthogonal pair in $\calU$ uses up
$1/6+1/6$ at each outcome of every button. Choose uniformly from an
orthonormal basis of its four-dimensional complement. This third preparation
has probability $(1-1/6-1/6)/4=1/6$ everywhere and can be distinguished from
both original states. With a particular pair we can do better.

\panel{\textbf{Theorem 3.} Allow mixtures, keep the four measurements fixed and
require uniformity for each message after averaging over any private randomness. A single measurement on a fresh copy
can perfectly distinguish at most \textbf{four} messages. Four are attainable with
support dimensions $1,1,2,2$.}

\textit{Upper bound.} If a positive measurement effect $0\le E\le I$ identifies one
message with certainty, it acts as the identity on that state's support and as zero
on each other support. Indeed, expectation zero of a positive operator on a
mixture forces it to annihilate every vector of positive weight. Apply this to
$I-E$ and $E$. Thus the supports are mutually orthogonal. Conversely their
projectors distinguish them. At most two supports have rank one by Theorem 1.
For $N$ messages we need $2N-2\le6$. At $N=4$ equality forces exactly two pure states and two states of rank two.

\sub{Construction with just one fair coin}
Write $K=ij$, $T_\pm=(i\pm K)/\sqrt2$, $w=-\omega^2$ and
$\tau=(-1+\sqrt3 K)/2$. Take the raw circle matrix with $(m,\ell,s,u)=(0,0,1,1)$
from \eqref{circle}. For $h=0,1,2$ form
\[
 Y=\begin{pmatrix}j&1\\ T_+&-T_+\\ wT_-&wT_-\end{pmatrix},\qquad
 v_h(r,k)=Y_{rk}\tau^{hr}/\sqrt6,\qquad v'_h=D_0v_h .
\]
The six vectors form an orthonormal basis. For like sign patterns the inner
product is $\sum_r\tau^{(h'-h)r}/3$, using $1+\tau+\tau^2=0$. For opposite signs
the two terms in each row cancel. Send $v_0$ or $v'_0$ for the first two messages.
For message three toss a fair coin between $v_1,v'_1$. For message four use
$v_2,v'_2$. Measure in this basis and group both branches of each mixture. The receiver needs no coin result.

\sub{Why the mixtures still look fair}
Each coordinate is uniform. For $h=0$ the singletons are uniform by \eqref{circle} and the flip. For a noncoordinate outcome let $c_r=\omega^{-dr^2-nr}$
and $H_k=\sum_r c_rY_{rk}\tau^{hr}$. Averaging the signs cancels their cross term,
giving $(|H_0|^2+|H_1|^2)/36$. In this sum the diagonal contributes six.
For $r<s$ put $G_{rs}(q)=\sum_kY_{rk}q\overline{Y_{sk}}$. Direct multiplication gives
\[
 (G_{01},G_{02},G_{12})(1)=\sqrt2(K,K\bar w,0),\qquad
 (G_{01},G_{02},G_{12})(K)=\sqrt2(j,-j\bar w,0).
\]
Since $\tau^{h(r-s)}$ lies in the real span of $1,K$, these cross terms lie in
$\CC j$ even after left and right multiplication by the complex chirps. Their
real parts vanish. The probability is $1/6$. \hfill$\square$

{\small If every message must have rank at least two, at most three fit. Mix the first two singletons equally to attain three.}

\head{10\quad THE COMPLEX MODEL}{Twelve uniform messages fill the space}
Write a quaternion as $q=a+bj$ with $a,b\in\CC$. We use complex planes for quaternionic vectors \cite[§9]{atlas} and the measurement lift \cite[§2]{fkn}. Define
\[
 M(q)=\begin{pmatrix}a&b\\-\bar b&\bar a\end{pmatrix},\qquad
 V_x=\begin{pmatrix}M(x_1)\\[-3pt]\vdots\\[-3pt]M(x_6)\end{pmatrix},
 \qquad P_z=V_zV_z^* .
\]
Here $x,z$ are unit vectors in $\HH^6$, in row order. Since $j a=\bar a j$,
$M$ preserves products and adjoints. Thus $V_z^*V_x=M(\ip{z}{x})$ and
$V_x^*V_x=I_2$. A right phase rotates the columns within their plane.
Each basis gives six orthogonal rank-two projectors $P_z$ summing to $I_{12}$.
For any unit $c\in\CC^2$,
\begin{equation}\label{plane}
 \|P_z V_x c\|^2=\|M(\ip{z}{x})c\|^2=|\ip{z}{x}|^2 .
\end{equation}
Consequently each line in the plane of an unbiased ray passes all four tests.
In this section preparation and decoding may use arbitrary complex states
and measurements. The tests remain exactly these four six-outcome measurements.

\panel{\textbf{Theorem 4.} For these four tests, pure states attain \textbf{twelve}
perfectly distinguishable messages, the maximum in $\CC^{12}$.
The construction allows four independently variable phase offsets.}

\sub{One column from each of twelve planes}
Use the representatives in \eqref{circle} divided by $\sqrt6$, before any further
right phase adjustment. Set $\ell=0$. For each $m=0,1$ and $s=\pm1$ choose
any unit complex number $\xi_{ms}$. Take the three phases
$u=\xi_{ms}\omega^t$, $t=0,1,2$. For each resulting vector $x$ select
\[
             V_x e_1\quad(s=+1),\qquad V_x e_2\quad(s=-1).
\]
Uniformity follows from \eqref{plane}. Different $m$ give orthogonal planes
by Section 8. For equal $m$ put $r=\bar u u'$ and write $\ip{x}{x'}=a+bj$.
The circle identity on page 8 gives
\[
       6a=2+2(1+ss')\re r,\qquad 6b=2i(s+s')\im r .
\]
Opposite signs select different columns and $b=0$ for any phases.
Equal signs select the same column index. For distinct $t$ in this triple
we have $\re r=-1/2$, so $a=0$. These are precisely the entries needed
in $V_x^*V_{x'}$. The selected vectors form an orthonormal basis. The support
argument of Section 9 bounds even mixtures by twelve. If every message must
be mixed, each needs two dimensions or more. Six fit by equally mixing
disjoint pairs of these twelve states. \hfill$\square$

Within a triple, $|b|=1/\sqrt3$. The complex lines are orthogonal even though
the quaternionic rays overlap. This argument is independent of the exhaustion.

\sub{What a phase changes}
For this column choice, varying $\xi_{ms}$ moves one triple in its span
(Appendix B.4). Multiplication by $\omega$ merely permutes the three messages.
Other phase changes give different sets of lines. Indeed the three coefficient
vectors there are orthogonal, so the line of $b(u)$ determines $u$ by the ratio
of its first two coefficients.

\head{10\quad THE COMPLEX MODEL, CONTINUED}{Two angles inside twelve fixed planes}
Think of making the choice in two steps. The four offsets $\xi_{ms}$ place
the twelve planes. Now freeze them. Within each plane, every line looks
fair to the four tests. The receiver needs all twelve chosen lines to be
orthogonal to one another. How many choices does that leave?

\panel{\textbf{Corollary 4.1.} Fix any four offsets in Theorem 4 and the
corresponding frames $V_x$. Choose one complex line in each of these twelve
planes. The choices give a perfectly distinguishable set precisely when,
for each $m=0,1$, all three lines of sign $s$ have the form
$\CC V_x c_s(\theta_m)$, where
\[
 c_+(\theta)=\begin{pmatrix}\cos\theta\\ i\sin\theta\end{pmatrix},\qquad
 c_-(\theta)=\begin{pmatrix}i\sin\theta\\ \cos\theta\end{pmatrix}.
\]
The two angles are independent, each modulo $\pi$.}

\sub{Why three choices must move together}
Let $X=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
For distinct labels $x=(m,s,t)$ and $y=(m',s',t')$, the overlap on the
previous page gives
\[
 V_x^*V_y=
 \begin{cases}
  0 & m\ne m',\\
  I_2/3 & m=m',\ s\ne s',\\
  i s\delta X/\sqrt3 & m=m',\ s=s',\ t\ne t',
 \end{cases}
 \qquad
 \delta=\begin{cases}
 +1 & t'-t\equiv1\pmod3,\\
 -1 & t'-t\equiv2\pmod3 .
 \end{cases}
\]
The last case uses $\bar u u'=\omega^{t'-t}$, so the common offset cancels.
For opposite signs the block is constant even when the offsets differ.

Write a chosen unit vector as $V_x c_x$. At fixed $m$, the middle block
forces each positive direction in $\CC^2$ to be perpendicular to each
negative direction. Fix one negative direction. Its orthogonal complement
is a single line, so all three positive directions share it. The three
negative directions share the perpendicular line.

\sub{Why one angle per group is enough}
The last block requires a positive unit representative $c$ to satisfy
$c^*Xc=2\re(\bar c_1 c_2)=0$. Remove a scalar phase so that $c_1$ is real
and $c_2$ purely imaginary. This also works if either entry vanishes.
Normalization gives $c_+(\theta_m)$, and $c_-(\theta_m)$ spans its
perpendicular line. Both have zero expectation of $X$. Substitution
proves sufficiency. The zero block lets the groups turn independently. \hfill$\square$

\panel{\textbf{A check by counting.} If only the two frame columns are allowed,
each angle is $0$ or $\pi/2$. Just four of $2^{12}=4096$ choices work.
Taking the first column everywhere keeps all 288 probabilities fair but
fails 36 ordered orthogonality checks.}

These two angles classify choices within the prescribed planes.
Section 12 gives an optimal code that cannot be obtained this way, even
after applying a symmetry of the tests.

\head{11\quad REFINEMENT}{Which triples can we split?}
Five mutually unbiased bases in complex dimension twelve are known
\cite[eqs.~(8)--(10)]{ct}. Group the outcomes of four bases into pairs.
Every vector of the fifth basis then gives six equal probabilities in
each grouped test. Could such a grouping explain our twelve messages?

To undo a grouping, pick an orthonormal pair in each outcome plane. This
splits each test into twelve outcomes. The question is whether the resulting
bases can be mutually unbiased, with every cross probability $1/12$.

\panel{\textbf{Theorem 5.} Three of the four triples admit such a refinement.
Only $(B_0,B_1,B_2)$ fails. Thus the quartet also admits no such refinement.
Here $B_0$ is the coordinate test and $B_1,B_2,B_3$
use $1,i,j$, respectively, in \eqref{basis}.}

\sub{A test using ordinary three-dimensional axes}
A split in a plane's frame has projectors $(I\pm A)/2$ for a traceless
Hermitian $2\times2$ matrix $A$ with $A^2=I$. Write its upper off-diagonal
entry as $h\in\CC$ and its first diagonal entry as $z\in\RR$.
The pair $(h,z)$ is a unit vector with inner product
$\re(\bar h h')+zz'=\tr(AA')/2$. Changing the sign swaps the outcomes.
We call $h=0$ vertical and $z=0$ horizontal.

For two frames from different tests let $V_x^*V_y=U/\sqrt6$.
The matrix $U$ is unitary. The trace of the product of the two split
projectors gives the squared overlap for signs $s,t=\pm1$,
\[
 \frac1{12}\left(1+st\,\frac{\tr(AUBU^*)}{2}\right).
\]
Thus each pair of axes must satisfy $A\perp UBU^*$.

\sub{Three explicit refinements}
Use the same Pauli axis in every printed frame of a given test.
$Z$ selects the two columns, $X$ their normalized sum and difference,
and $Y$ the normalized combinations with coefficients $(1,\pm i)$.
Each row below makes a separate choice.
\begin{center}
\begin{tabular}{@{}lcccc@{}}\toprule
Triple & $B_0$ & $B_1$ & $B_2$ & $B_3$\\\midrule
$013$ & $Z$ & $X$ & -- & $X$\\
$023$ & $Z$ & -- & $X$ & $Y$\\
$123$ & -- & $Z$ & $X$ & $Y$\\\bottomrule
\end{tabular}
\end{center}
Coordinate comparisons preserve the vertical line and the horizontal
plane under transport, as does the $B_1,B_2$ comparison.
For $B_1,B_3$ and $B_2,B_3$ the transports are, respectively,
\[
 M(g)(I+sM(j))/\sqrt2,\qquad M(g)(I-sM(ij))/\sqrt2 ,
\]
where $g$ is the unit phase of the chirp overlap and $s$ the product of
the two outcome signs. Since $M(j)=iY$ and $M(ij)=iX$, the first
conjugation takes $X$ to the vertical and keeps $Y$ horizontal.
The second takes $Y$ to the vertical. The diagonal phase preserves these
properties. This verifies every row.

\head{11\quad REFINEMENT, CONTINUED}{Nine planes rule out the last triple}
Use the axes $A_r$ for coordinate outcomes $(r,0)$ and $b_n,c_n$ for
the plus outcomes of $B_1,B_2$. On $(h,z)$ let $R$ multiply $h$ by
$\rho=\omega^2$ and $V$ multiply $h$ by $-i$, both fixing $z$.
The coordinate blocks and the plus-to-plus blocks require
\[
 \begin{aligned}
 b_n&\perp A_0,\ R^{-n}A_1,\ R^n A_2,\\
 c_n&\perp A_0,\ R^{-1-n}A_1,\ R^{-1+n}A_2,\\
 b_n&\perp VR^{-(m-n)^2}c_m .
 \end{aligned}
\]
Indices are modulo three. For the last line the normalized block is
$U=M(i(1+i)\omega^{-(m-n)^2}/\sqrt2)$, since completing the square
gives $\sum_r\omega^{r^2+hr}=i\sqrt3\,\omega^{-h^2}$.

\textit{A vertical axis.} If any $A_r$ is vertical, all $b_n,c_n$ are
horizontal. As $V$ is a quarter turn, the last equation gives equality of
lines $b_n=R^{-(m-n)^2}c_m$. Taking $n=m$ and then $(n,m)=(0,1),(1,0)$
forces $R^2b_0=b_0$, impossible. If some $b_n$ is vertical, all $A_r,c_m$
are horizontal. Then $A_0$ must be parallel to $R^{-1-m}A_1$ for every $m$.
This is impossible too. A vertical $c_m$ gives the same contradiction using $b_n$.

\textit{No vertical axis.} Write $A_r=(h_r,z_r)$ and put
\[
 u=z_0\bar h_1 h_2,\qquad v=z_1\bar h_2 h_0,\qquad w=z_2\bar h_0 h_1 .
\]
Each triple with a common normal has zero determinant. Expansion gives
$\im[\rho^{-n}(u+\rho^d v+\rho^{-d}w)]=0$ for $d=0,1$ and all $n$.
Only zero is real both before and after multiplication by $\rho$. Thus $u+v+w=u+\rho v+\rho^2 w=0$, giving
$(u,v,w)=u(1,\rho,\rho^2)$.
If $u=0$ then all $z_r=0$. Some $A_0,R^{-n}A_1$ are nonparallel,
forcing a vertical $b_n$.

Otherwise rescale and orient each $A_r$ to make $|h_r|=1$, $z_r>0$.
This multiplies $u,v,w$ by a common real factor. Rotate so $h_0=1$.
Equal moduli give $z_r=\zeta$ for all $r$. Since $u^3=uvw=\zeta^3$,
$v/\zeta=\bar h_2$ and $w/\zeta=h_1$ are cube roots of unity. Write
$h_1=\rho^a,\ h_2=\rho^b$. Then $v/u=\rho$ gives $a+b=1$ modulo three.
Put $(n,m)=(n',m')+(a-2,a-2)$. This gives $a=b=2$ in the new labels
and preserves $m-n$.

Each triple now contains two distinct directions $(\rho^j,\zeta)$.
A normal is $(2\zeta\rho^k,1)$, where $k$ is the missing index.
These indices are $(1,2,2)$ for the $b_n$ and $(2,1,1)$ for the $c_n$.
For $n=m=0,1$ the last condition gives $1+4\zeta^2\im\rho=0$ and
$1+4\zeta^2\im\rho^2=0$. Their sum is $2=0$. \hfill$\square$

\sub{Can the system be two separate copies?}
\textbf{Corollary 5.1.} Only the triple $012$ is reducible. It is a direct sum
of a complex triple and its conjugate, by grouping the two internal coordinates.
Only scalars commute with the other triples or with the quartet.

Take any pair among $B_0,B_1,B_2$. A commuting matrix has blocks $X_x$
and $Y_y$ in the two frames. Thus $X_x M(h_{xy})=M(h_{xy})Y_y$, where
$M(h_{xy})=V_x^*V_y$ is diagonal and $h_{xy}\ne0$. The two diagonal
entries are constant across blocks. The upper right entries satisfy
$b_x=(h_{xy}/\bar h_{xy})c_y$. If one is nonzero, all are, forcing every
cross ratio $h_{00}h_{11}/(h_{01}h_{10})$ to be real. Use indices
$0,1$ with $k=0$ for coordinates and sign $+$ otherwise. For pairs $01,02,12$
the ratios are $\omega,\omega,\omega^2$ by the blocks above. The lower left
entries vanish likewise. Thus it acts by two scalars on the original
internal coordinates. The $(0,0),(0,1)$ block of the $n=0$ plus projector of
$B_3$ is $M(j)^*/6$, forcing the scalars to coincide. \hfill$\square$

\head{12\quad A SECOND CONSTRUCTION}{Another way to hide twelve messages}
\panel{\textbf{Theorem 6.} There is a second orthonormal basis of uniform
messages for these tests, inequivalent to every choice in Corollary 4.1.
We allow unitary and antiunitary maps permuting the test projectors, as
well as permutations and phase changes of the messages.}

\sub{One seed gives all twelve vectors}
Choose $t$ on the unit circle with positive imaginary part and
$t+\bar t=\delta=1-\sqrt3$. Take $(d')^2=\omega t/2$.
Either root works. For a fixed reference take $\re d'>0$. Set
\[
 z=-t^2,\qquad g=d'(1+\bar z),\qquad
 K=\omega+\bar t+g,\qquad L=1+\omega\bar t+g .
\]
Uniformity will follow from two identities.
\[
 |K|^2=|\omega+\bar t|^2+|g|^2>0,\qquad
 \operatorname{Re}(K\bar L)=-1+\delta+|g|^2=0.
\]
Indeed $\bar g=-\omega^2 t g$. This cancels the real cross terms in both
expansions. Moreover $t^2+\bar t^2=\delta^2-2=2\delta$ gives
$|g|^2=1-\delta$. Define
\[
 a=\omega^2 t d',\qquad c=-\frac{\bar K}{\sqrt2\,|K|},
 \qquad b=\omega t c .
\]
Thus $a,b,c,d'$ all have modulus $1/\sqrt2$, $cK$ is real and $cL$ is
purely imaginary. Read the array in row order, taking two entries per block.
Divide by $\sqrt6$ to get $v$.
\[
 \begin{array}{c|cc|cc}
  &\multicolumn{2}{c|}{k=0}&\multicolumn{2}{c}{k=1}\\
 r&\text{first}&\text{second}&\text{first}&\text{second}\\\midrule
 0&1&0&0&z\\
 1&a&b&c&d'\\
 2&\omega^2a&-\omega b&-\omega^2c&\omega d'
 \end{array}
\]

\sub{The three operations}
In block $(r,k)$ let $F=\diag(\omega^r,\omega^{-r})$, let $D$ multiply
both entries by $(-1)^k$, and set $S(x,y)=(\bar y,\bar x)$.
Our messages are
\[
       v_{\sigma,h,n}=F^n D^{(1-h)/2} S^\sigma v,
       \qquad \sigma=0,1,\quad h=\pm1,\quad n=0,1,2 .
\]
Each operation permutes the test projectors. $F$ shifts the Fourier label,
$D$ interchanges the signs and $S=-Z\cJ$, where $\cJ(x,y)=(-\bar y,\bar x)$ in each block.
The form of $M$ shows that $\cJ$ commutes with each test projector. Conjugation by $Z$ fixes $M(i)$ and negates $M(j)$.

\sub{Why they are orthogonal}
Write $(x_{rk},y_{rk})$ for the entries before dividing by $\sqrt6$.
Group the coordinates into pairs $(x_{rk},y_{-r,k})$, using indices modulo
three. Within a pair $F$ and $D$ act by the same scalar on both entries.
The two seeds $v,Sv$ restrict, before normalization, to unit vectors in
each pair. Their inner product there is the conjugate of
$x_{rk}y_{rk}+x_{-r,k}y_{-r,k}=0$, directly from the table.

The two orbits are therefore perpendicular. Within either orbit we have
\[
 \ip{v_{\sigma,h,n}}{v_{\sigma,h',n'}}=
 \tfrac16\sum_{r,k}\omega^{(n'-n)r}(hh')^k.
\]
This vanishes for distinct labels. The twelve states form an orthonormal basis.

\head{12\quad A SECOND CONSTRUCTION, CONTINUED}{Every message passes every test}
The coordinate probabilities follow by inspection. Since the operations on
the preceding page permute the outcomes, we need only verify the seed for the remaining
three settings. The following check keeps all phases and the order of
quaternion multiplication explicit.

\sub{Three Fourier coefficients}
Let $P=(a,\bar b)^T$, $Q=(c,\overline{d'})^T$ and $R=(-d',\bar c)^T$.
Conjugate the second entry of $6V_x^*v$. Write the resulting vector as
\[
     T_0+\omega^{-n}T_1+\omega^{-2n}T_2.
\]
For each setting and sign we will have $\sum_r\|T_r\|^2=6$.
It remains to show
\[
        H=T_0^*T_1+T_1^*T_2+T_2^*T_0=0.
\]
Indeed the squared norm is $6+2\operatorname{Re}(\omega^{-n}H)$.

\sub{The two tests with complex entries}
Here $B_1,B_2$ correspond to $d=0,1$.
Put $h_0=\omega^{-d}$ and $\gamma=1$ for $d=0$, $\gamma=-i$ for $d=1$.
The frames in Section 10 give
\[
 T_0=(1,\epsilon\gamma\bar z)^T,\qquad
 T_1=h_0(P+\epsilon\gamma Q),\qquad
 T_2=h_0\omega^2 Z(P-\epsilon\gamma Q).
\]
The squared norms sum to $2+2\|P\|^2+2\|Q\|^2=6$.
The constant part of $H$ vanishes since $a=-z\overline{d'}$ and
$P^*ZP=Q^*ZQ=0$. Using $z\bar b=-\omega^2t\bar c$ and
$a\bar c-\bar b d'=-\overline{d'}(1+z)\bar c$, its remaining part is
\[
 \omega H=\begin{cases}
 \epsilon(cK-\overline{cK}) & d=0,\\
 -i\epsilon(cL+\overline{cL}) & d=1.
 \end{cases}
\]
Both vanish by the choice of $c$.

\sub{The fourth test}
For $B_3$ we have $d=2$.
The matrix $M(j)^*$ exchanges the components with a sign. Reindex the
$k=1$ contribution by $r\mapsto-r$ before gathering powers of
$\omega^{-n}$. This gives
\[
 T_0=(1-\epsilon z,0)^T,\qquad
 T_1=\omega P+\epsilon ZR,\qquad
 T_2= ZP+\epsilon\omega^2 R.
\]
The squared norms sum to six because $2\omega^2 P^* ZR=-\delta=\operatorname{Re} z$.
The constant part of $H$ is $\omega a+d'\bar z+\bar a+\omega z\overline{d'}=0$.
The terms linear in $\epsilon$ from $T_0^*T_1$ and $T_2^*T_0$ cancel.
The remaining coefficient $P^*R\,\omega+R^*P$ equals
$\omega(-\bar a d'+b\bar c)-a\overline{d'}+\bar b c=0$.
This completes the Fourier check. Every probability is $6/36=1/6$.

\sub{A direct check without Fourier cancellation}
The program \texttt{one\_angle.py} constructs the projectors from the coordinate basis and
\eqref{basis} and the twelve columns from page 14. It compares the squared projected
lengths directly. The calculation uses $t^4-2t^3-2t+1=0$, obtained by
multiplying $\delta^2-2\delta-2=0$ by $t^2$. With $q=2d'$, $G=2K$ and
$E=\sqrt{2G\bar G}$, we have $q^2=2\omega t$ and $c=-\bar G/E$.
Multiplying the seed array by $2E$ clears denominators. The resulting
squared norm is $24E^2$.

\head{12\quad TWO OPTIMAL CODES}{What a change of coordinates cannot hide}
We have two orthonormal bases of twelve messages. We still need to show that
a symmetry of the four tests cannot turn one into the other.

On every block put $\cJ(x,y)=(-\bar y,\bar x)$. This antiunitary squares to
$-I$ and commutes with each test projector by the form of $M$. Each unit
message $v$ determines a \emph{parent plane} $\operatorname{span}_{\CC}(v,\cJ v)$.
This is the plane of \eqref{plane}, since each block $(a,-\bar b)$ of $v$ gives
the quaternion $a+bj$. For distinct orthogonal messages $v,w$ put
\[
             p(v,w)=|\ip{v}{\cJ w}|^2.
\]
This is the squared length of the projection of $w$ onto the parent plane
of $v$, since $v$ and $\cJ v$ are orthonormal. It is zero exactly when
the planes are perpendicular, because both planes are invariant under $\cJ$.

Let $U$ be a unitary or antiunitary permuting the 24 test projectors.
Then $U\cJ U^{-1}\cJ^{-1}$ is complex linear and commutes with all of
them. By Corollary 5.1 it is a scalar of modulus one. Thus $p$ is preserved.
Message phases and permutations also preserve its multiset.

\sub{Count the pairs}
For the first code, \eqref{plane} identifies $p$ with the squared quaternionic
overlap. The three blocks on page 11 give the first row below for every
offset and angle. For the second code, equal $\sigma$ and equal $n$ give
zero. With equal $\sigma$ and different $n$, rows 1 and 2 of the seed give
\[
 p=\tfrac13 |ab+hh'cd'|^2
   =\tfrac1{12}|t^2+hh'|^2=\tfrac16(1+hh'\delta).
\]
For different $\sigma$ the last two rows cancel, giving $p=(1-hh')^2/36$.
These counts prove inequivalence and complete Theorem 6. \hfill$\square$

\begin{center}\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lccccc@{}}\toprule
Unordered pairs by $p$ & $0$ & $1/9$ & $1/3$ & $(2-\sqrt3)/6$ & $\sqrt3/6$\\\midrule
First code & \sig{\textbf{36}} & 18 & 12 & 0 & 0\\
Second code & \sig{\textbf{24}} & 18 & 0 & 12 & 12\\\bottomrule
\end{tabular}
\end{center}

\begin{center}
\begin{minipage}[t]{.45\linewidth}\centering
{\small\sffamily\bfseries First code\quad / \quad Two groups}\par\smallskip
\makebox[\linewidth][c]{\firstgrid}
\end{minipage}\hfill
\begin{minipage}[t]{.45\linewidth}\centering
{\small\sffamily\bfseries Second code\quad / \quad One group}\par\smallskip
\makebox[\linewidth][c]{\secondgrid}
\end{minipage}
\end{center}
{\small\textbf{Figure 1.} Each row and column represents a message.
Teal marks $p>0$, light grey marks $p=0$, and the diagonal is blank.
Each unordered pair appears twice. Order the triples by $(m,s)$ on
the left and $(\sigma,h)$ on the right, with $+$ first in each group
and Fourier indices $0,1,2$ within each triple.}

\head{12\quad TWO OPTIMAL CODES, CONTINUED}{Why all twelve needles turn together}
The right side of Figure 1 records which choices constrain one another.
The phases of those constraints matter too. We first show that a single
choice of phases makes all the constraints real.

\panel{\textbf{Corollary 6.1.} Fix the twelve parent planes of the second code.
There are unit representatives $u_i$ of the original messages such that
every orthogonal choice of one line in each plane has the form
\[
       \CC\big(\cos\theta\,u_i+\sin\theta\,\cJ u_i\big),
       \qquad \theta\in\RR/\pi\mathbb Z .
\]
The same angle applies to all twelve planes. Every such choice is uniform.}

\sub{A consistent choice of phases}
Put $A=\ip{v_{0,+,0}}{\cJ v_{0,+,1}}\ne0$ and choose a unit $p_0$
such that $p_0^2=A/|A|$. Multiply the four triples by the indicated scalars.
\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lcccc@{}}\toprule
$(\sigma,h)$ & $(0,+)$ & $(0,-)$ & $(1,+)$ & $(1,-)$\\\midrule
Multiplier & $p_0$ & $ip_0$ & $i\bar p_0$ & $\bar p_0$\\\bottomrule
\end{tabular}
\end{center}
For the resulting representatives $u_i$, every
$r_{ij}=\ip{u_i}{\cJ u_j}$ is real. Indeed for $\sigma=0$ and
different Fourier indices, the unadjusted overlaps are, up to sign,
$ i\,\overline{ab+hh'cd'}/\sqrt3$.
For equal signs they are real multiples of $A$. For opposite signs they
are real multiples of $iA$, since $(t^2-1)/(t^2+1)$ is purely imaginary.
The second orbit conjugates these values up to sign. Nonzero cross-orbit
overlaps are real and occur only for opposite signs. Rephasing multiplies
an overlap by the conjugate of the product of the two multipliers. The
table therefore handles all pairs at once.

\sub{One triangle and a connected graph}
Choose unit vectors $\alpha_i u_i+\beta_i\cJ u_i$.
Since $\ip{\cJ u_i}{u_j}=-\bar r_{ij}$, orthogonality for $i\ne j$ is
\[
              r_{ij}(\bar\alpha_i\beta_j-\bar\beta_i\alpha_j)=0 .
\]
Join $i$ to $j$ when $r_{ij}\ne0$. Across an edge the two coefficient
lines are complex conjugates. Within either orbit, all different Fourier
indices are linked. The three indices at a fixed sign give a triangle.
Opposite signs link the orbits, so the graph is connected.

Going around a triangle identifies a line with its conjugate. It therefore
has a real representative. Connectivity forces this very line everywhere,
which gives the common angle. Conversely, any such angle solves every
equation. For a test projector $B$ the cross term
$\ip{u_i}{B\cJ u_i}=\ip{Bu_i}{\cJ Bu_i}$ vanishes, and the two diagonal
terms agree. Uniformity follows for the whole circle. \hfill$\square$

\panel{\textbf{The graph of a single code.} For any optimal basis, join pairs with $p>0$.
There are at most two components. One message from each of three would
give three orthogonal unbiased quaternionic rays by \eqref{plane}, contradicting
Theorem~1. Figure~1 realizes both possibilities. In \emph{Eleven Overlap Patterns}
\cite{companion} we use this catalogue to classify all optimal complex codes.}

\head{13\quad SCOPE AND REPRODUCTION}{What the four tests establish}
Each message must look uniform to the four tests. Equal but biased distributions
could also conceal messages. A receiver may use a different measurement.
All maxima refer to the stated quartet and its lift. They are unchanged
by a common unitary, outcome permutations and choices of frame within
the outcome spaces. Other quartets require separate arguments.

\sub{Where the results enter}
The catalogue \cite[§§8--9]{atlas} gives the isolated rays, the circles and the
obstruction inside their union. We prove exhaustion. Sun \cite[Thm.~9.3]{sun}
also uses a triangle-free graph, for a pair of complex bases. For quaternionic
bases see \cite[§5]{cd}, \cite[§9.3]{review} and, in dimension three, \cite{mac}.
For complex product triples in dimension six see \cite{mw}.

Uniform decoding bases also follow from the tensor construction in
\cite[Thm.~2.16]{fkn}. With six outcomes the product Fourier basis works
because powers $1$ through $5$ of each defining unitary have a clock factor
with zero expectation. Four such tests use $6^4$ dimensions.

Here \eqref{plane} gives $P_zP_wP_z=P_z/6$ across tests \cite{fkn,kim}.
The rank-one decoder projectors satisfy $\tr(D_jP_z)=1/6$, so the decoder
algebra is complementary to each test algebra \cite[Thm.~1]{sz}.
Grouping pairs of outcomes of ordinary mutually unbiased bases \cite[Prop.~3.7]{bh} gives $\tr(PQ)=1/3$ in dimension twelve. The trace alone does not imply the compression identity above.
Realifying complex lines \cite[Cor.~6.3]{cc} and then complexifying gives
$P\oplus\bar P$, as in our first triple. A direct sum \cite[Def.~2.7]{fkn}
does not settle whether all the prescribed planes can be split into
mutually unbiased bases. Theorem~5 answers that question for each triple.

\sub{Replaying the proof checks}
Download \texttt{Two-Is-the-Limit-Verification.zip} from
\href{https://doi.org/10.5281/zenodo.25658740}{doi:10.5281/zenodo.25658740}
and extract it into a fresh directory.
Use 64-bit Python 3.10 or later with assertions enabled. The short run checks
Sections 10--12. The full run adds the quaternionic proof, which requires
C++17 and OpenMP. Appendix C checks local uniqueness by hand.
\begin{center}
\begin{tabular}{@{}ll@{}}
Complex only & \texttt{python -B verify\_all.py --complex-only}\\
Complete & \texttt{python -B verify\_all.py --threads 6}
\end{tabular}
\end{center}
\begingroup\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}p{.32\linewidth}p{.645\linewidth}@{}}\toprule
Claim & Evidence and argument\\\midrule
Theorem 1 and Lemma 2 & Sections 4--8, \texttt{spectral.py}, \texttt{cover.cpp}, \texttt{cover.bin}, \texttt{budgets.py}, \texttt{regions.py}, \texttt{physical.py}\\
Theorem 3 & \texttt{mixed.py} and the support bound in Section 9\\
Theorem 4, Corollary 4.1 & \texttt{complex12.py}, \texttt{twelve.py}, \texttt{angles.py} and the line argument on page 11\\
Theorem 5, Corollary 5.1 & \texttt{check\_triples.py}, the nine axes and the commutant on page 13\\
Theorem 6, Corollary 6.1 & \texttt{one\_angle.py}, the symmetry argument on page 16 and the graph on page 17\\\bottomrule
\end{tabular}
\par\endgroup
{\footnotesize SHA-256\quad\texttt{e59f327d683dd4bed410e89e09b4500b8e243e8515fc54bdb1c0e688f619e410}\par}

\head{APPENDIX A\quad INTEGER COVER}{How a whole cell is excluded}
This appendix specifies the bounds needed to audit \texttt{cover.cpp}. The binary
file stores only instructions and integer witnesses. Its packet format is documented
in the verification README. Any instruction that fails its test stops the replay.

\sub{A.1\quad Enclosures with shared variables}
Take $S=2^{42}$. Store an integer center $v$, slopes $d_j$, and nonnegative error
$e$ as in Section 6. Write $r=e+\sum|d_j|$. The same seven unit variables are
used throughout each cell, so linear terms can cancel. Addition and negation are
exact. For multiplication, retain the constant $v_1v_2/S$ and the seven linear
terms $(v_1d_{2j}+v_2d_{1j})/S$, truncating each product toward zero separately.
The unrounded error in scaled units is bounded by
\[
           (|v_1|e_2+|v_2|e_1+r_1r_2)/S .
\]
Truncate these three products too, then add 24 units. There are at most
$1+14+3=18$ truncations, each costing less than one. The guard
$|v|+r\le64S$ bounds the unsigned products by $2^{96}$ before division,
and $18\cdot64^2S+24<2^{63}$ afterwards.

For a weighted exclusion the seven supplied weights are integers divided by $S$
after exact rescaling, each of magnitude at most one. Sum their products with
the centers and slopes, and the absolute weights times the errors. Add 80 error
units for at most $7(1+7+1)=63$ truncations. Only the strict inequality
$|v|>r$ permits rejection. The certificate supplies no
proposed narrower intervals. A weight vector that does not prove the strict
inequality fails the check.

\sub{A.2\quad Phase bounds}
At a cell midpoint $|x|\le7$, evaluate sine and cosine at $x/16$ on the scale
$H=2^{48}$. The argument is exact. Sum through degrees 17 and 16, respectively.
For $|x/16|\le1/2$ the first omitted terms cost less than one unit. If $a$ bounds
the error of the previous scaled term, the next error for even index $k$ is at most
\[
            1+\frac{a/4+3/2}{k(k-1)} .
\]
Two multiplications and an integer division give this recurrence. The sine uses
a larger denominator. Summing the errors for both series costs at most 40 units.
Four complex squarings with error update $a\mapsto3a+3$ give 3360 units.
After division by 64, the center and linear slope at radius $w\le1/8$ cost
at most $(3360/64+1)(1+1/8)+3<192$ units including rounding. The
second derivative is bounded by one, so the remaining Taylor allowance is
$w^2/2$. The integer implementation adds 192 units to the truncated allowance.

The integer approximations to $\pi$ and $\sqrt3/2$ err by less than one $S$-unit.
The largest period shift uses $2\pi$. Terminal tests shrink the two angular radii
by at least 100 units to absorb rounding in shifts and line coordinates. Free $b$
is reduced modulo $2\pi$ before the local argument.

\head{APPENDIX B\quad LOCAL CERTIFICATES}{How small errors stay small}
\sub{B.1\quad Fourier derivatives}
Use $Q_*=2^{120}$, distinct from the column $Q$ in Section 4. The alternating
series for $4(\arctan(1/2)+\arctan(1/3))$ with 82 terms per arctangent
bounds the stored $\pi$ within one unit. After period reduction, the argument
divided by 16 has modulus below $1/2$. For a phase, the degree-32 exponential
series has remainder at most $2^{-33}/33!<1/Q_*$. Term rounding and the tail
cost under 40 units. Four squarings as in Appendix A leave fewer than $10^5$
units including argument rounding.

For each real row write $F_i(x)=\re\sum_n a_n e^{i n\cdot x}$, retaining separate
terms for powers of $\zeta$. The code checks $\|n\|_1\le32$, $|n_j|\le8$, fewer
than $10^4$ terms and $\sum|a_n|\le1000$. Multiplication of approximate unit
phases with absolute errors $e_1,e_2$ costs at most $e_1+e_2+e_1e_2+2/Q_*$.
At most 32 variable factors and one root of unity cost under $10^8$ scaled units
per monomial. Thus $10^{16}/Q_*$ bounds each value and each first or second
derivative error, allowing factors up to 64 and coefficient rounding.

Let $w_l$ denote half-widths, $C$ the selected derivative columns and
$\delta_n=\sum_l|n_l|w_l$. The total variation of the selected gradient in row
1-norm about $x_0$ is bounded by
\[
 \sum_{j\in C,l}|\partial_j\partial_l F_i(x_0)|w_l+
 \frac12\sum_n|a_n|\Big(\sum_{j\in C}|n_j|\Big)\delta_n^2 .
\]
Expand each exponential to first order with remainder at most $\delta_n^2/2$.
Increase central quantities by the stated errors. Multiply the row bounds by
$|M|$ and add the row sums of $|I-MJ(x_0)|$. Each supplied $M$ has integer
entries divided by $10^{12}$. This proves \eqref{kappa} using integer comparisons.

For a tube, all seven widths enter the bound, even though $b$ is held fixed in the
uniqueness argument. The $b$ bands have half-width $\pi/192$ and the transverse
radius is $1/1500$, padded by 16 units after rounding up. For isolated lifts the
phase formulas in Section 5 give half-widths at most $3\cdot10^{-12}$ for the
three row phases, including rounding. The dephased coordinate drift is bounded
by $\sum_n|a_n|\delta_n$ plus the central error.

\sub{B.2\quad Physical boxes}
Each left multiplication by a unit quaternion has orthonormal real columns.
Every Hessian entry of a squared raw overlap therefore has modulus at most two.
A box of radius $10^{-9}$ contributes at most $2\cdot20^2\cdot10^{-9}$ to each
Jacobian row sum. Integer square roots enclose the measurement coefficients
within $1/Q_*$. With 24 real inputs of modulus at most one at the center, each
linear component has modulus at most 24 and error at most $24/Q_*$. Summing
four squares and differentiating gives safe errors $10000/Q_*$ per value and
$1000/Q_*$ per Jacobian entry.

\head{APPENDIX B\quad CONTINUED}{A finite test for continuous overlaps}
\sub{B.3\quad The quarter-circle comparison}
At each quarter turn of \eqref{circle} the raw real coordinates lie in
\[
    \{0,\ \pm1,\ \pm\sqrt2/2,\ \pm\sqrt2/4,\ \pm\sqrt6/4\}.
\]
The checker recognizes these values in the cyclotomic ring, then uses integer
square roots with error below $1/Q_*$ per component. For the center overlaps
from Section 8 form the polynomial
\[
 p(t)=|A_0+(A_1-A_3)t+A_2t^2|^2
       -(6\cdot0.07500001)^2(1+t^2)^2 .
\]
Use the indicated rational approximations and clear denominators. If $p_j$
are its power coefficients, its degree-four Bernstein coefficients are
$\sum_{j=0}^i p_j\binom{i}{j}/\binom{4}{j}$. The Bernstein basis is nonnegative
and sums to one. Where necessary, subdivide at $1/2$ by repeated averaging,
clearing powers of two. All coefficients on the resulting pieces are positive
after at most three levels. The closed endpoints are included.

The sum of absolute interpolation weights is $1+2t/(1+t^2)\le2$.
The resulting normalized circle error is at most $4/Q_*$. Including the
isolated vector's box, the normalized overlap error is at most
$2\cdot10^{-9}+(1+2\cdot10^{-9})4/Q_*<10^{-8}$. Subtraction proves
\eqref{mixed} for every phase.

\sub{B.4\quad Independent coordinates for the complex check}
The program \texttt{complex12.py} orders coordinates by $r$, then $k$, then the two
entries of each complex block. For each label $(m,s)$ the selected vector,
multiplied by $\sqrt{12}$, has the form
\[
        b_{ms,0}+u b_{ms,1}+\bar u b_{ms,-1}.
\]
The script writes these vectors directly in $\mathbb Z[i,\sqrt2,\omega]$.
All twelve coefficient vectors have Gram matrix $4I_{12}$. Thus the four
triples lie in mutually orthogonal three-dimensional subspaces. Within each
subspace the three phases of Section 10 give the order-three Fourier basis
up to phases and normalization.

For each test outcome let $Z$ be its frame before normalization, so $Z^*Z=D I_2$
with $D=1$ or $6$. Write $b(u)$ for the displayed vector. The check expands
$\|Z^*b(u)\|^2$ in powers of $u$ from $-2$ to $2$. Its constant coefficient
is $2D$ and the other four vanish. Dividing by $12D$ gives the required
$1/6$. The $4\cdot24\cdot5=480$ coefficient comparisons cover every choice
of the four phase offsets. Setting them all to one also gives a direct check of
144 Gram entries and 288 probabilities.

The script \texttt{angles.py} uses six Laurent variables, one per offset
and one for each $e^{i\theta_m}$. Conjugation inverts each variable.
Scaling the frames by $\sqrt{12}$ and the direction vectors by $2$ gives
coefficients in $\mathbb Z[\zeta_{24}]$, where $\zeta_{24}=e^{i\pi/12}$.
It compares all $4\binom{12}{2}=264$ off-diagonal block entries with
page 11 after scaling by $12$. The resulting decoder has Gram matrix
$48I_{12}$ and all 288 projection numerators equal $8D$ identically.
Dividing by $48D$ gives $1/6$. The line argument proves necessity.

For Theorem 5, \texttt{check\_triples.py} checks 18 coordinate blocks and
nine Gauss blocks. For the three successful refinements it constructs all
the columns and checks $3\cdot3\cdot12^2=1296$ cross probabilities.
The script \texttt{complex12.py} separately checks the Gauss blocks
and 27 coordinate blocks, including the nine for $B_3$.

\head{APPENDIX C\quad LOCAL UNIQUENESS}{Ruling out branches near the eight circles}
Could another solution lie just off either line? Section 6 bounds the
transverse distance inside each tube by $1/1500$. We prove uniqueness
out to $1/700$ for every fixed $b$. This gives an alternative to the
192 interval checks per line in Section 7. The global cover is still needed.

\sub{Finding both lines}
If $b$ varies freely while the other six angles stay fixed, the coefficients
of $L$ in $R_0,R_1$ force $\Gamma_0(p)=\Gamma_0(q)=0$. Thus
$(0,-e^{i\chi}N_2,e^{-i\chi}N_1)$ is parallel to $N$ over $\CC$.
For $N=(1,0,0)$ the remaining equations require
$q_1/q_2=\bar T e^{2i\chi}$ and $p_1/p_2=\omega^2\bar T e^{2i\chi}$.
Neither denominator can vanish, since its numerator would then vanish.
The ratios cannot both be real. Otherwise $N_0=0$, and parallelism forces
$N_1=N_2=h=1/\sqrt2$ and $\chi=\pi/2$. We get
\[
 (\bar T+1)\sin\psi=0,\qquad (\omega\bar T+\omega^2)\cos\psi=0.
\]
This gives the two $(\psi,t)$ pairs of Section 6. In both cases
$U_1=U_2=0$ and $U_0=\pm i\sqrt3$, so $c=0$ modulo $\pi$.

\sub{A bound uniform in the free phase}
Let $s=\sqrt3$, $e=(-1)^\ell$ on line $\ell$ and
$(a,B,S,X,\tau,C)=d(\alpha,\beta,\psi,\chi,t,c)$ with $b$ fixed.
Use $(R_p,R_q)=(R_1,R_0)$ on line 0 and $(-R_0,R_1)$ on line 1.
Put $\gamma=(\omega^2,1)_\ell$, $K=(\omega-1,is)_\ell$.
Differentiation on the line gives
\[
\begin{aligned}
 dR_p&=iLa-h\gamma(2iB+2X+\tau),& dV&=-es(X+\tau+C),\\
 dW&=es(2iB-X)+4hK\bar L a,&
 dR_q-eL\,dW/s&=h\gamma(5ia+esS).
\end{aligned}
\]
Let $M$ be the largest modulus of $dR_p,dR_q,dV,dW$. The last identity
gives $|a|\le0.45M$ and $|S|\le1.30M$. Since $|K|=s$, we have
$|2iB-X|\le1.86M$ and $|2X+\tau|\le2.06M$.
Thus $|\tau|\le5.78M$ and $|C|\le5M$. The maximum increment is at most $6M$.

\sub{Bounding the remainder}
Along a transverse direction of maximum norm one, the frame is a product
of three plane rotations. In Euclidean norm the first and second derivatives
of $p,q$ are bounded by $3,9$ and those of $N$ by $\sqrt2,4$.
Each $R$ is a difference of two bilinear forms with unit phase factors of
rates at most two. The product rule gives $|R''|\le2(4+9+12+20+4)=98$.

The factor $N_k^2+2\omega^2N_jN_l\lambda_k$ equals $N^t M_k N$, where
$M_k$ fixes coordinate $k$ and interchanges $j,l$ with weight
$\omega^2\lambda_k$. Its matrix and first two derivatives have operator
norm at most one. The scalar factor and its derivatives are therefore bounded
by $1,4,20$. For $U_k$ the bounds become $3,10,60$.
Hence $|V''|\le83$ and $|W''|\le2(60+40+12)=224$.

Fix $b$ and suppose there is a second zero at transverse distance $d>0$.
For its displacement the linear term must cancel the remainder, so
$M\le224d^2/2$. Hence $d\le6M\le672d^2$, impossible for $d\le1/700$.
This proves uniqueness uniformly in $b$. \hfill$\square$

\head{NOTES AND REFERENCES}{Provenance and references}
\sub{Scope of the computational evidence}
The archive in Section 13 contains the certificate, data and checker
source. The checker verifies each proposed exclusion or subdivision
without rerunning the search that found it. The proof also relies on
the written reductions, the implementation, the compiler and the runtime.
The checks are internal. Independent human review remains outstanding.
There is no proof-assistant formalization.

\textbf{Contributions and AI assistance.} I wrote the prompts and read the outputs.
I spent more than a year learning the mathematics and experimenting with
different ways to understand and explain the problem.

Claude (Opus 5.6) identified the purity issue, supplied numerical evidence for
four messages, raised the complex comparison with initial lower bounds, gave
a proof of the three-test obstruction and suggested the direct-sum test.
ChatGPT (Codex) shortened that proof and assisted with the quaternionic
catalogue, both complex constructions, their angle freedoms on fixed planes,
the refinements, the commutant and symmetry arguments, programming, drafting
and review. AI tools also helped check the literature.

\sub{References}
\begingroup\small
\makeatletter
\renewcommand{\section}[2]{}%
\makeatother

\endgroup
\end{document}